\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=0.9in]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={The maximum order of a degree-five oriented clique is 16},
  pdfauthor={Aafi Khan Malek · Independent researcher},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\title{The maximum order of a degree-five oriented clique is 16}
\author{Aafi Khan Malek · Independent researcher}
\date{December 2026}

\begin{document}
\maketitle

\section{Abstract}\label{abstract}

The largest oriented clique with maximum total degree at most five has
16 vertices. This determines the exact value in the range 16--18 given
by Dybizbański, Ochem, Pinlou and Szepietowski. A direct counting and
structure argument excludes order 18. A finite reduction excludes order
17: Lean 4 verifies the reduction from an arbitrary candidate graph to a
ledger of 299 Boolean formulas, verifies a refutation of every indexed
formula, and combines those refutations into the graph theorem. The
lower bound is a previously published construction, also checked in
Lean. This result concerns oriented cliques, not the oriented chromatic
number of all degree-five graphs.

\section{1. Statement and prior bound}\label{statement-and-prior-bound}

An oriented graph has no loops and at most one arc between each
unordered pair. It is an \emph{oriented clique} if each pair of distinct
vertices is linked, in one direction or the other, by a directed path of
length at most two. We use the sum of indegree and outdegree as the
degree.

\textbf{Theorem.} Every finite oriented clique of maximum total degree
at most five has at most 16 vertices, and there is such a clique with 16
vertices.

Corollary 25 of Dybizbański et al.~{[}1{]} gives the prior range 16--18.
The 16-vertex witness in {[}1{]} provides the lower bound; the
formalization uses that witness, not a new construction. The upper bound
is the conjunction of the order-18 argument and the order-17 exclusion
below.

\section{2. The counting bound and the order-18
obstruction}\label{the-counting-bound-and-the-order-18-obstruction}

\subsection{Saturation}\label{saturation}

Write \(d^-(v),d^+(v)\) for the in- and outdegrees. If the order is
\(n\), there are \(\binom n2\) pairs to be joined. The number of arcs
plus the number of directed two-paths is \[
\sum_v \bigl((d^-(v)+d^+(v))/2+d^-(v)d^+(v)\bigr)\le 17n/2.
\] The maximum summand occurs only at degree splits \((2,3)\) and
\((3,2)\). Thus \(n\le18\). If \(n=18\), every vertex has one of those
splits and every pair has exactly one connecting arc or directed
two-path. Two-paths with coincident endpoints are impossible because
opposite arcs are forbidden. The number of outdegree-three vertices
equals the number of outdegree-two vertices, because total indegree
equals total outdegree. Denote these two sets by \(P,N\); each has nine
vertices.

\subsection{The two type classes are directed
9-cycles}\label{the-two-type-classes-are-directed-9-cycles}

Fix a vertex \(v\). There are 12 directed two-paths with endpoint \(v\):
five other vertices are adjacent to \(v\), and each of the remaining 12
must be reached by exactly one such path. Counting the two-paths by
their middles yields \[
12=\sum_{v\to u}d^+(u)+\sum_{u\to v}d^-(u)
  =10+|N^+(v)\cap P|+|N^-(v)\cap N|.
\] For \(v\in P\), the last two counts add to \(2+d_P^+(v)-d_P^-(v)\),
so \(d_P^+=d_P^-\); for \(v\in N\) the same reasoning gives
\(d_N^+=d_N^-\). Let \(s(v)\) be this common internal in- and outdegree.
Let \(e\) be the number of internal arcs on \(P\), which equals the
number on \(N\) by counting total degree on each side: both sides have
total degree 45 and see the same crossing arcs.

Count the unordered pairs within \(P\) by their unique connection. There
are \(e\) arcs, \(\sum_{v\in P}s(v)^2\) two-paths with a middle in
\(P\), and \(\sum_{v\in N}(2-s(v))(3-s(v))\) two-paths with a middle in
\(N\). Thus \[
36=e+54-5e+\sum_v s(v)^2.
\] Consequently \(\sum_v(s(v)-1)^2=(4e-18)-4e+18=0\), so \(s(v)=1\)
everywhere. In either type class, the oriented graph is therefore a
disjoint union of directed cycles. Length 3 is impossible because an
adjacent pair also has a directed two-path. Length 4 is impossible
because each opposite pair has two directed two-paths. Lengths 1 and 2
are forbidden by definition. A partition of nine into lengths at least
five has only one part. Each type class is one directed 9-cycle.

\subsection{The last obstruction}\label{the-last-obstruction}

Number \(P\) around its directed cycle, using subscripts modulo 9. Each
\(N\) vertex has one outgoing arc to \(P\), and each \(P\) vertex has
one incoming arc from \(N\); label \(N_i\) so that \(N_i\to P_i\). Write
\(B_{ij}=1\) if \(P_i\to N_j\).

For a pair \(P_i,P_j\), the connections through \(N\) have indicators
\(B_{ij}\) and \(B_{ji}\). Therefore \(B_{ij}+B_{ji}=0\) for cyclic
distance one or two, and is 1 for cyclic distance three or four. For
\(N_i,N_j\) the connections through \(P\) have the \textbf{same}
indicators. Consequently the squares of the two undirected 9-cycles
coincide on the same set of labels.

In the square of the standard 9-cycle, adjacent labels at cycle distance
one have two common neighbors, whereas labels at cycle distance two have
one common neighbor. Any adjacent pair in another 9-cycle has two common
neighbors in that cycle's square. Therefore the undirected \(N\)-cycle
can only use edges of the undirected \(P\)-cycle, and must be that
cycle. Its orientation is either forward or reverse.

If forward, \(N_i\to N_{i+1}\to P_{i+1}\) and \(N_i\to P_i\to P_{i+1}\)
duplicate a connection, impossible. Thus \(N_i\to N_{i-1}\).

Now the pair \(P_i,N_{i+2}\) cannot have an arc or a directed two-path
from \(N_{i+2}\) to \(P_i\), by the matching and the two internal
cycles. A two-path from \(P_i\) through \(P_{i+1}\) is excluded because
\(B_{i+1,i+2}=0\). Its only possible connection is through \(N_{i+3}\),
so \(B_{i,i+3}=1\). Similarly for \(P_i,N_{i-2}\) the only possible
connection is through \(P_{i+1}\), so \(B_{i+1,i-2}=1\). Substituting
\(i+2\) for \(i\) in the latter gives \(B_{i+3,i}=1\). These two entries
are forbidden together by the uniqueness of the connection between
\(P_i\) and \(P_{i+3}\). This contradiction rules out order 18.

\section{3. The order-17 exclusion}\label{the-order-17-exclusion}

This part is a computer-assisted proof. The Lean code is the complete
specification of the finite reduction and certificate checks. The
outline below explains how the theorem follows from those checks.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{From an arbitrary graph to one of 253 anchor patterns.} The
  formal reduction normalizes an anchor and its local neighbourhood and
  partitions the admissible local data by degree and adjacency patterns.
  It keeps the original graph as a witness to satisfiability through the
  normalization. The patterns are not assumed exhaustive from an
  external enumerator: the coverage needed by the deduction is proved in
  Lean.
\item
  \textbf{From the patterns to a ledger of 299 formulas.} A formula
  records an orientation and constraints including the degree bound and
  the directed path coverage of every pair. Some patterns are discharged
  directly; others use further counted path constraints or splits, with
  coverage and symmetry proved in Lean. The exact ledger contains 147
  unit, 40 base, 18 strengthened, 52 pilot, 26 cube, and 16 final
  entries. The key theorem, \texttt{order17\_ledger\_sat} in
  \texttt{Order17Ledger.lean}, says that an arbitrary 17-vertex
  candidate yields a satisfying assignment to at least one formula
  \textbf{in Lean's own ledger}.
\item
  \textbf{Refuting those formulas, not merely matching their filenames.}
  A SAT solver supplies LRAT certificates. The transport into Lean
  tracks the original assertions, their compilation to CNF, and the
  concrete clauses used by the certificate. For each index \(i\), Lean
  checks a theorem of type \texttt{Refuted\ i}, referring to the formula
  at position \(i\) in the ledger. The replay constructs proofs of the
  reverse-unit-propagation steps needed to derive the empty clause. File
  digests aid reproducibility but are not premises of the graph theorem.
\item
  \textbf{Assembly.} Importing the 299 indexed refutations discharges
  the exhaustivity reduction's unsatisfiability premise.
  \texttt{DegreeFiveOClique.no\_order17} follows. Combining it with the
  order-18 obstruction and the counting bound gives
  \texttt{DegreeFiveOClique.upper16}, for an arbitrary finite vertex
  type. The verified 16-vertex witness then gives
  \texttt{DegreeFiveOClique.maximum16}.
\end{enumerate}

The end-to-end audit lists only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound} for \texttt{upper16}.
The proof does not need the solver to be trusted: the kernel checks the
deductions entered as proofs. Running the default Lake build does not
replay this full result.

\section{4. Evidence and reproduction}\label{evidence-and-reproduction}

The
\href{https://github.com/Aafimalek/novel-discoveries/tree/8d7190c1efa91ef7e6ed9891132d5da11e6a1990/degree-five-oriented-cliques}{pinned
source and proof ledger} contain Lean sources, scripts, evidence indices
and a smaller smoke test. The
\href{https://github.com/Aafimalek/novel-discoveries/blob/8d7190c1efa91ef7e6ed9891132d5da11e6a1990/degree-five-oriented-cliques/order17/profile/README.md}{full
replay instructions} pin Lean 4.19.0. They include an
artifact-independent route using fresh solver certificates, followed by
the kernel assembly and audit. The original checked build used a freshly
rebuilt set of 76 project modules and verified the hashes of 9,078
generated modules. The full set of compiled proof modules occupied
approximately 355 GB unpacked; allow additional space for intermediates.
A conditional assembly test is available but is not a proof of the
theorem.

The accompanying source archive excludes the bulky compiled caches and
is not a claim of a new independent full replay. The public branch
records the audited source and output. This manuscript is a preprint; it
has not been independently peer-reviewed.

\textbf{AI assistance.} The proof development and formalization were
prepared with OpenAI assistance at Aafi Khan Malek's direction. ORCID:
\href{https://orcid.org/0009-0008-3211-5028}{0009-0008-3211-5028}.

\section{References}\label{references}

{[}1{]} J. Dybizbański, P. Ochem, A. Pinlou and A. Szepietowski,
\emph{Oriented cliques and colorings of graphs with low maximum degree},
Discrete Mathematics \textbf{343} (2020), 111829.
\href{https://doi.org/10.1016/j.disc.2020.111829}{doi:10.1016/j.disc.2020.111829}.

\end{document}